\documentclass[11pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Sharp stability for inscribed parallelograms in regular even-gons},
  pdfauthor={Yiheng Fang}
}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}

\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\vertices}{vert}
\DeclareMathOperator{\round}{round}
\newcommand{\E}{\mathcal E_n}
\newcommand{\BM}{d_{\mathrm{BM}}}
\newcommand{\R}{\mathbb R}

\title{Sharp stability for inscribed parallelograms\\in regular even-gons}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Let \(P_n\) be a regular \(n\)-gon of circumradius one, where \(n\ge 10\)
and \(n\equiv 2\pmod 4\). We prove that its multiplicative Banach--Mazur
distance to a parallelogram is \(L_n=\cos\alpha+1/(2\cos\alpha)\), where
\(\alpha\) is the multiple of \(2\pi/n\) nearest to \(\pi/4\).
This proves two conjectured equalities of Lassak.
The optimal centered parallelograms form two dihedral orbits related by
polarity. For every centered inscribed parallelogram \(Q\), we bound the
excess of its covering dilation over \(L_n\) from below by a constant times
the Euclidean Hausdorff distance of its vertex set to the nearest optimal
vertex set. We determine the best constant for each \(n\) and show that it
is asymptotic to \(\pi/(2\sqrt{2}\,n)\). Up to symmetry, the unique
nonoptimal equality case is obtained by moving corresponding vertices
halfway along the edges between two optimal positions.
\end{abstract}

\section{Introduction}

How closely can a parallelogram approximate a regular polygon if the
parallelogram must lie inside the polygon and a concentric dilate must
cover it? For an even number of sides, the least dilation factor is the
multiplicative Banach--Mazur distance to the square. The positions that
attain this distance also determine a stability question. How much must
the dilation increase when the vertices of the parallelogram move away
from every optimal position?

Lassak \cite{Lassak2021} determined the distance for the regular hexagon
and for regular polygons with a multiple of four sides. For \(8j+2\) and
\(8j+6\) sides, \(j\ge 1\), he obtained upper bounds by intersecting the
polygon with two perpendicular axes of symmetry and conjectured that
both bounds are sharp \cite[Theorem~2, parts (II) and (IV)]{Lassak2021}.
Lassak and Szarek restated the conjecture as Problem~19 following
Theorem~22 in \cite[Section~7.1]{LassakSzarek2026}. We prove both
equalities, classify the optimal centered positions, and determine the
sharp linear stability inequality for inscribed parallelograms.

\subsection{Notation and results}

Throughout the paper, \(n\ge 10\) and \(n\equiv 2\pmod 4\). Write
\(e(\theta)=(\cos\theta,\sin\theta)\) and put
\[
 t=\frac{\pi}{n},\qquad c=\cos t,\qquad s=\sin t,\qquad
 P=P_n=\conv\{e(2kt):0\le k<n,\ k\in\mathbb Z\}.
\]
The dihedral group \(G\) of \(P\) is generated by rotation through \(2t\)
and reflection in the horizontal axis. Set
\begin{equation}\label{eq:angles}
 \alpha=2t\,\round(n/8),\qquad C=\cos\alpha,\qquad S=\sin\alpha,
 \qquad L=L_n=C+\frac{1}{2C}.
\end{equation}
The nearest integer to \(n/8\) is unique. For \(n=8j+2\) we have
\(\alpha=2jt\), and Lassak's upper bound is \(C+\tfrac12\sec\alpha\).
For \(n=8j+6\) we have \(\alpha=(2j+2)t\), and the bound is
\(C+S\csc((4j+2)t)\). In the latter case \((4j+2)t=\pi/2-t\).
Since \(2CS=\sin(2\alpha)=c\) in both cases, the two bounds take the
common form \(L_n\).

An \emph{inscribed parallelogram} will mean a parallelogram
\(Q=\conv\{\pm x,\pm y\}\) with \(x,y\in\partial P\) linearly independent.
Its covering dilation is
\[
 \lambda(Q)=\min\{\ell>0:P\subseteq\ell Q\}.
\]
For a convex body \(H\) containing the origin in its interior, write
\(H^\circ=\{w\in\R^2:w\cdot z\le 1\text{ for all }z\in H\}\).
Let \(R_\theta\) denote rotation through \(\theta\) about the origin.
Define
\begin{equation}\label{eq:orbits}
 A=\conv\{\pm(1,0),\pm(0,c)\},\qquad
 B=\frac{c}{L}R_{\pi/2}(A^\circ),\qquad
 \E=GA\cup GB,
\end{equation}
where \(GH=\{gH:g\in G\}\). Thus \(A\) has a pair of opposite polygon
vertices and a pair of opposite edge midpoints as its vertices, while
\(B=[-1/L,1/L]\times[-c/L,c/L]\).

For nonempty finite sets \(X,Y\subset\R^2\) we use the Euclidean
Hausdorff distance
\[
 d_H(X,Y)=\max\left\{
 \max_{x\in X}\min_{y\in Y}|x-y|,\,
 \max_{y\in Y}\min_{x\in X}|y-x|\right\}.
\]
With \(\vertices Q\) denoting the vertex set of \(Q\), put
\[
 \rho_n(Q)=\min_{E\in\E}d_H(\vertices Q,\vertices E).
\]
This choice of distance measures the displacement of the four vertices
in the fixed circumradius-one normalization. Both \(\lambda\) and
\(\rho_n\) are \(G\)-invariant.

The two lengths
\begin{equation}\label{eq:lengths}
 U=\frac{sS}{cL},\qquad V=\frac{sC}{L}
\end{equation}
are the distances traveled by two adjacent vertices along their respective
edges from \(A\) to a suitable image of \(B\). Define
\begin{equation}\label{eq:constant}
 h=1-\frac{sU}{2}+\frac{UV}{4},\qquad
 \gamma_n=\frac{s\min\{cC,S\}}{2ch}
\end{equation}
and let
\[
 Q_*=\conv\left\{
 \pm\left(1-\frac{sU}{2},\frac{cU}{2}\right),
 \ \pm\left(-\frac{V}{2},c\right)\right\}.
\]

\begin{theorem}\label{thm:main}
Every member of \(\E\) is inscribed. For every inscribed parallelogram
\(Q\) one has \(\lambda(Q)\ge L_n\), with equality precisely for
\(Q\in\E\). Moreover,
\[
 \min_{Q\notin\E}\frac{\lambda(Q)-L_n}{\rho_n(Q)}=\gamma_n,
 \qquad
 \lim_{\substack{n\to\infty\\n\equiv 2\pmod 4}}
 \frac{\gamma_n}{t}=\frac{1}{2\sqrt{2}}.
\]
The minimum is over inscribed parallelograms outside \(\E\), and its
minimizers are exactly the members of \(GQ_*\).
\end{theorem}

\begin{corollary}\label{cor:BM}
For any nondegenerate parallelogram \(H\) and any invertible affine
image \(P'\) of \(P_n\), one has \(\BM(H,P')=L_n\).
The origin-centered parallelograms satisfying
\(Q\subseteq P_n\subseteq L_n Q\) are exactly the members of \(\E\).
\end{corollary}

Corollary~\ref{cor:BM} resolves Problem~19 of
\cite{LassakSzarek2026}. Its distance assertion is affine invariant.
The stability assertion in Theorem~\ref{thm:main} concerns positions
inside a fixed regular polygon. A related stability problem for the
disk was studied by Grundbacher and Kobos \cite{GrundbacherKobos2026}.
They proved stability of linear order for the parallelogram as a
maximizer of the Banach--Mazur distance to the disk among centrally
symmetric planar convex bodies. Here all the competing parallelograms
are affinely equivalent, and the vertex metric distinguishes their
positions.

\subsection{Outline of the proof}

In Section~\ref{sec:segment} we place representatives of the two orbits on the same pair of
edges. Moving the vertices at constant speeds between these positions
gives a segment in the two edge parameters. Two vertices of \(P\) give
a lower bound for the covering dilation that is exact along the entire
segment. After multiplication by the determinant of the half-diagonals,
the excess dilation on the segment is a quadratic vanishing at both
ends. The distance to \(\E\) is piecewise linear, with its maximum at
the midpoint.

In Section~\ref{sec:global} we compare all other positions with this midpoint.
The incircle excludes pairs of half-diagonals whose angle differs
from a right angle by at least \(t\). Symmetry then reduces the problem
to the same two edges. In rescaled coordinates the two vertex tests
give a term proportional to the absolute difference of the coordinates.
This term controls the change in both the determinant
and the distance when we move off the segment. The comparison remains
strict away from the segment even arbitrarily close to its endpoints.
Section~\ref{sec:bm} deduces the distance formula and shows that every
optimal centered parallelogram is inscribed.

\section{The two positions and the segment joining them}
\label{sec:segment}

Let \(\varepsilon=1\) if \(n\equiv 2\pmod 8\) and
\(\varepsilon=-1\) if \(n\equiv 6\pmod 8\). By \eqref{eq:angles},
\(\alpha=\pi/4-\varepsilon t/2\). The double-angle identities give
\begin{equation}\label{eq:trig}
 \begin{aligned}
  2C^2&=1+\varepsilon s, & 2S^2&=1-\varepsilon s, & 2CS&=c,\\
  L&=C+S/c, & L^2&=2+\frac{s^2}{2(1+\varepsilon s)}.
 \end{aligned}
\end{equation}
For the last equality, expand \((C+1/(2C))^2\).
Substitution in \eqref{eq:lengths} gives
\begin{equation}\label{eq:sum}
 U=\frac{s}{2+\varepsilon s},\qquad
 V=\frac{s(1+\varepsilon s)}{2+\varepsilon s},\qquad U+V=s.
\end{equation}
In particular \(0<U,V<s\). From \eqref{eq:lengths} and
\eqref{eq:constant} we obtain the relations
\begin{equation}\label{eq:KM}
 K=cCU=SV,\qquad M=\max\{U,V\},\qquad
 \frac{K}{M}=\min\{cC,S\},\qquad \gamma_n=\frac{Ks}{2Mch}.
\end{equation}
The elementary bounds
\begin{equation}\label{eq:small}
 0<s<t\le\frac{\pi}{10}<\frac25,\qquad
 h>1-\frac{s^2}{2}>\frac9{10}
\end{equation}
will suffice throughout.

\subsection{Edge coordinates and polarity}

The edge from \(e(2kt)\) to \(e(2(k+1)t)\) has outer unit normal
\(e((2k+1)t)\) and supporting line at distance \(c\) from the origin.
Thus \(P\) contains the disk of radius \(c\) and lies in the disk of
radius one, both centered at the origin. As \(n/2\) is odd, one edge
has normal angle \(\pi/2\). Parametrize the edges with normal angles
\(t\) and \(\pi/2\) at unit speed by
\begin{equation}\label{eq:edges}
 \begin{aligned}
 x(u)&=(1-su,cu), & 0&\le u\le 2s,\\
 y(v)&=(-v,c),    & -s&\le v\le s.
 \end{aligned}
\end{equation}
On this rectangle of parameters write
\begin{equation}\label{eq:det}
 \begin{aligned}
 Q(u,v)&=\conv\{\pm x(u),\pm y(v)\},\\
 D(u,v)&=\det(x(u),y(v))=c(1-su+uv).
 \end{aligned}
\end{equation}
Since \(D(u,v)\ge c(1-4s^2)>0\), each \(Q(u,v)\) is inscribed.
We have \(Q(0,0)=A\). For \(0\le z\le 1\) set
\[
 Q_z=Q(zU,zV),\qquad D_z=D(zU,zV).
\]
In particular, \(Q_{1/2}=Q_*\) and \(D_{1/2}=ch\).

\begin{lemma}\label{lem:polar}
We have \(Q_1\in GB\) and \(\lambda(A),\lambda(B)\le L\).
\end{lemma}

\begin{proof}
Since \(A^\circ=[-1,1]\times[-1/c,1/c]\), two adjacent vertices of
\(B\) are \((1,c)/L\) and \((-1,c)/L\). Their images under
\(R_{-\alpha}\in G\) are
\[
 \begin{aligned}
 \frac1L(C+cS,cC-S)&=(1-sU,\varepsilon cU),\\
 \frac1L(-C+cS,S+cC)&=(-\varepsilon V,c).
 \end{aligned}
\]
Indeed, \eqref{eq:trig} gives \(cC-S=\varepsilon sS\),
\(-C+cS=-\varepsilon sC\), and \(L-C-cS=s^2S/c\).
When \(\varepsilon=1\) these images are \(x(U),y(V)\).
When \(\varepsilon=-1\), reflection in the horizontal axis takes
them to \(x(U),-y(V)\). Thus \(Q_1\in GB\), and \(B\) is inscribed.
In particular, the two orbits in \eqref{eq:orbits} are distinct,
since all four vertices of \(Q_1\) lie in edge interiors.

Put \(R=R_{\pi/2}\). The vectors \(R\,e(2kt)\) run through the outer
unit normals of the edges of \(P\). Hence
\[
 cR(P^\circ)=\{w:w\cdot R\,e(2kt)\le c\text{ for }0\le k<n,\ k\in\mathbb Z\}=P.
\]
Polarity reverses inclusions, so \(A\subseteq P\) implies
\(P\subseteq cR(A^\circ)=LB\). In turn,
\(B^\circ=\{(a,b):|a|+c|b|\le L\}\), whence \(cR(B^\circ)=LA\).
Applying the same argument to \(B\subseteq P\) gives \(P\subseteq LA\).
\end{proof}

\subsection{Two vertex tests}

For independent \(x,y\) and \(Q=\conv\{\pm x,\pm y\}\), a point
\(p=\xi x+\eta y\) lies in \(\ell Q\) precisely when
\(|\xi|+|\eta|\le\ell\). Solving for the coefficients and testing
containment at the vertices of \(P\) yields
\begin{equation}\label{eq:gauge}
 |\det(x,y)|\,\lambda(Q)
 =N(x,y):=\max_{p\in\vertices P}
 \bigl(|\det(p,y)|+|\det(x,p)|\bigr).
\end{equation}
The function \(N\) is convex in the pair \((x,y)\), since each term
in the maximum is a sum of absolute values of linear functions.

\begin{lemma}\label{lem:tests}
For the parameters in \eqref{eq:edges}, put \(a=u/U\) and \(b=v/V\).
Then
\begin{equation}\label{eq:tests}
 D(u,v)\bigl(\lambda(Q(u,v))-L\bigr)
 \ge K\bigl(|a-b|+sa(1-b)\bigr).
\end{equation}
Equality holds along the segment \(a=b=z\), \(0\le z\le 1\). Thus
\begin{equation}\label{eq:profile}
 D_z\bigl(\lambda(Q_z)-L\bigr)=Ks z(1-z).
\end{equation}
\end{lemma}

\begin{proof}
The points \(p_\pm=(C,\pm S)\) are vertices of \(P\).
In \eqref{eq:gauge} use
\(\det(p_+,y)+\det(x,p_+)\) and
\(\det(p_-,y)-\det(x,p_-)\) as lower bounds for \(N(x,y)\).
For \(x=x(u)\), \(y=y(v)\) these bounds are
\[
 cC+(1-su)S+(vS-cuC),\qquad
 cC+(1-su)S-(vS-cuC).
\]
Taking their maximum and subtracting \(LD(u,v)\), we obtain
\[
 D(u,v)\bigl(\lambda(Q(u,v))-L\bigr)
 \ge |cuC-vS|+cu(sC-Lv),
\]
where we used \(cL=cC+S\). Now \(cCU=SV=K\) and \(LV=sC\)
give \eqref{eq:tests}.

At \(z=0,1\) the right-hand side of \eqref{eq:tests} vanishes.
Lemma~\ref{lem:polar} therefore gives
\(\lambda(Q_0)=\lambda(Q_1)=L\).
Since the two moving vertices depend affinely on \(z\), convexity of
\(N\) implies
\[
 \begin{aligned}
 D_z\bigl(\lambda(Q_z)-L\bigr)
 &\le L\bigl((1-z)D_0+zD_1-D_z\bigr)\\
 &=LcUVz(1-z)=Ks z(1-z).
 \end{aligned}
\]
This agrees with \eqref{eq:tests} at \(a=b=z\).
\end{proof}

\subsection{Distance to both orbits}

For \(a=u/U\), \(b=v/V\) and either \(i=0\) or \(i=1\), matching
the four vertices of \(Q(u,v)\) to the corresponding vertices of
\(Q_i\) gives
\begin{equation}\label{eq:matching}
 \rho_n(Q(u,v))\le\max\{U|a-i|,V|b-i|\}.
\end{equation}
Indeed, the parametrizations in \eqref{eq:edges} have unit speed,
and the matching bounds both directed distances. On the segment,
the better of these two matchings gives the exact distance even
when all dihedral images are allowed.

\begin{lemma}\label{lem:distance}
For \(0\le z\le 1\),
\[
 \rho_n(Q_z)=M\min\{z,1-z\}.
\]
\end{lemma}

\begin{proof}
The upper bound follows from \eqref{eq:matching}. For the lower
bound, consider \(Z=\bigcup_{E\in\E}\vertices E\). Measure arclength
on each edge from its initial endpoint in the counterclockwise
orientation. The points of \(Z\) on every edge have coordinates
\begin{equation}\label{eq:sites}
 0,\qquad U,\qquad s,\qquad 2s-U,\qquad 2s.
\end{equation}
In fact, the orbit of \(A\) supplies all polygon vertices and edge
midpoints. The vertices \(x(U),y(V)\) of \(Q_1\) have coordinates
\(U,s+V=2s-U\), respectively, and their negatives have the same
coordinates on the opposite edges. Rotations act transitively on
the edges and preserve these coordinates. Reflections interchange
\(U\) and \(2s-U\). Lemma~\ref{lem:polar} now gives \eqref{eq:sites}.

For \(p\) in the relative interior of an edge, a nearest point of \(Z\)
lies on the same edge. Indeed, consider the closed sector bounded by
the rays from the origin through the two endpoints. Any point outside
the sector lies strictly across at least one of its bounding lines
from \(p\). Reflection in this line preserves \(Z\) and strictly
decreases the distance to \(p\), since the two normal components
have opposite nonzero signs. A nearest point must therefore lie in
the sector. Its intersection with \(\partial P\) is exactly the
edge, as every ray in the sector meets the edge and has a unique
boundary point.

For \(0<z<1\), the coordinate \(zU\) of \(x(zU)\) lies between
\(0\) and \(U\), and the coordinate \(s+zV\) of \(y(zV)\) lies
between \(s\) and \(s+V\). By \eqref{eq:sites} their distances to
\(Z\) are \(U\min\{z,1-z\}\) and \(V\min\{z,1-z\}\).
The larger of these distances is a lower bound for the directed
distance from \(\vertices Q_z\) to \(\vertices E\) for every
\(E\in\E\). At \(z=0,1\) both sides vanish.
\end{proof}

Combining Lemma~\ref{lem:distance} with \eqref{eq:profile} gives
\begin{equation}\label{eq:ratio}
 \frac{\lambda(Q_z)-L}{\rho_n(Q_z)}
 =\frac{Ks}{M D_z}\max\{z,1-z\},\qquad 0<z<1.
\end{equation}
At \(z=1/2\) this is \(Ks/(2Mch)=\gamma_n\). To prove sharp
stability we must show that the variation of the determinant cannot
lower this value elsewhere on the segment or off it.

\section{The global stability inequality}
\label{sec:global}

\subsection{Angular reduction}

\begin{lemma}\label{lem:reduce}
Every inscribed \(Q\) either satisfies
\(\lambda(Q)-L>\gamma_n\rho_n(Q)\) or has a dihedral image of the
form \(Q(u,v)\) in \eqref{eq:edges}--\eqref{eq:det} with \(u+v\le s\).
\end{lemma}

\begin{proof}
Write \(Q=\conv\{\pm x,\pm y\}\) and choose the order so that the
counterclockwise angle \(\beta\) from \(x\) to \(y\) lies in \((0,\pi)\).
Put \(\delta=|\beta-\pi/2|\). The distances from the origin to the
lines through \(x,y\) and \(x,-y\) are respectively
\[
 \frac{|\det(x,y)|}{|x-y|}\qquad\text{and}\qquad
 \frac{|\det(x,y)|}{|x+y|}.
\]
The disk of radius \(c\) lies in \(\lambda(Q)Q\). It follows that
\begin{align*}
 \lambda(Q)^2
 &\ge c^2\frac{\max\{|x-y|^2,|x+y|^2\}}{\det(x,y)^2}\\
 &=c^2\frac{|x|^{-2}+|y|^{-2}+2\sin\delta/(|x||y|)}{\cos^2\delta}\\
 &\ge \frac{2c^2}{1-\sin\delta},
\end{align*}
where the last step uses \(|x|,|y|\le 1\).

Suppose first that \(\delta\ge t\). Then
\(\lambda(Q)\ge T:=\sqrt{2(1+s)}\). By \eqref{eq:trig} and
\eqref{eq:small},
\[
 T^2-L^2\ge s\left(2-\frac{s}{2(1-s)}\right)>\frac{5s}{3},
 \qquad T-L>\frac{5s}{6\sqrt{2(1+s)}}.
\]
The Hausdorff distance between two nonempty antipodally symmetric
finite sets in the unit disk is at most \(\sqrt{2}\). For any point
of either set, choose the sign of a point of the other set so that
their scalar product is nonnegative. Thus \(\rho_n(Q)\le\sqrt{2}\).
Since
\(\min\{cC,S\}\le\min\{C,S\}=\sqrt{(1-s)/2}\), we obtain
\[
 \gamma_n\rho_n(Q)
 \le\frac{s}{2h\sqrt{1+s}}
 <\frac{5s}{9\sqrt{1+s}}<T-L.
\]
The strict inequalities use \(h>9/10\) and \(6\sqrt{2}<9\).

Now let \(\delta<t\). Choose an edge containing each of \(x,y\),
allowing either incident edge at a polygon vertex. The direction of
a point of an edge differs from its outer normal direction by at most
\(t\). Choose real arguments of \(x,y\) differing by \(\beta\), and
lift the corresponding normal angles \(\theta_x,\theta_y\) to within
\(t\) of those arguments. Then
\[
 \bigl|(\theta_y-\theta_x)-\pi/2\bigr|<3t.
\]
The normal difference is an even multiple of \(t\), whereas \(\pi/2\)
is an odd multiple. Thus the difference is \(\pi/2-t\) or \(\pi/2+t\).
In the second case replace \((x,y)\) by \((y,-x)\), with normal angles
\(\theta_y,\theta_x+\pi\), to obtain the first difference.
Rotating the first normal to angle \(t\) takes the second to angle
\(\pi/2\). The rotation belongs to \(G\), so we obtain \eqref{eq:edges}.

Finally, the reflection
\[
 F=\begin{pmatrix}-s&c\\c&s\end{pmatrix}
\]
has axis of angle \((\pi/2+t)/2\), an integer multiple of \(t\).
Hence \(F\in G\). Direct multiplication gives
\(Fy(v)=x(s-v)\) and \(Fx(u)=y(s-u)\). If \(u+v>s\), the parameters
\(s-v,s-u\) still satisfy \eqref{eq:edges} and have sum
\(2s-u-v<s\).
\end{proof}

\subsection{Comparison with the midpoint}

\begin{lemma}\label{lem:comparison}
For the parameters in \eqref{eq:edges} with \(u+v\le s\),
\begin{equation}\label{eq:stability}
 \lambda(Q(u,v))-L\ge\gamma_n\rho_n(Q(u,v)).
\end{equation}
Equality holds precisely at
\((u,v)=(0,0),(U/2,V/2),(U,V)\).
\end{lemma}

\begin{proof}
Write \(a=u/U\), \(b=v/V\), and set
\[
 \Delta=|a-b|,\qquad
 d(a,b)=\frac{D(u,v)}{c}=1-sUa+UVab,\qquad
 \rho=\rho_n(Q(u,v)).
\]
We have \(0<d(a,b)\le 1\) since \(u\ge 0\) and \(v\le s\), and
\(d(1/2,1/2)=h\). By \eqref{eq:KM} and Lemma~\ref{lem:tests}, it
suffices to show
\begin{equation}\label{eq:normalized}
 \Delta+sa(1-b)\ge\frac{s}{2h}\,d(a,b)\,\frac{\rho}{M}.
\end{equation}

If \(a>1\), then \(Ua+Vb\le s=U+V\) by the hypothesis and
\eqref{eq:sum}, so \(b<1\).
Thus \(\Delta=(a-1)+(1-b)>0\) and \eqref{eq:matching} with \(i=1\)
gives \(\rho/M\le\Delta\). The left side of \eqref{eq:normalized}
is at least \(\Delta\), and the right side is at most
\(s\Delta/(2h)<\Delta\).

Suppose \(0\le a\le 1\). Let
\[
 r=\min\{a,1-a\},\qquad w=|a-1/2|.
\]
Choose \(i\in\{0,1\}\) with \(|a-i|=r\). Since \(|b-i|\le r+\Delta\),
\eqref{eq:matching} yields
\begin{equation}\label{eq:distance-bound}
 \rho/M\le r+\Delta.
\end{equation}
We first compare the two sides of \eqref{eq:normalized} on the
diagonal \(b=a\). For \(0\le z\le1\),
\[
 \left|\frac{d}{dz}d(z,z)\right|=U|-s+2Vz|\le Us\le s^2.
\]
It follows that \(d(a,a)\le h+s^2w\). Using
\(a(1-a)=r(1/2+w)\), we get
\begin{equation}\label{eq:diagonal}
 sa(1-a)-\frac{s}{2h}d(a,a)r
 \ge s\left(1-\frac{s^2}{2h}\right)rw.
\end{equation}

Next keep \(a\) fixed and vary \(b\). The left side of
\eqref{eq:normalized} satisfies
\[
 \Delta+sa(1-b)=sa(1-a)+\Delta+sa(a-b)
 \ge sa(1-a)+(1-s)\Delta.
\]
On the right, \(|d(a,b)-d(a,a)|=UVa\Delta\le s^2\Delta\).
Together with \eqref{eq:distance-bound}, \(d(a,b)\le 1\), and
\(r\le 1/2\), this gives
\[
 \begin{aligned}
 d(a,b)\frac{\rho}{M}
 &\le d(a,b)r+d(a,b)\Delta\\
 &\le d(a,a)r+(1+s^2/2)\Delta.
 \end{aligned}
\]
By \eqref{eq:diagonal}, subtracting the right side of
\eqref{eq:normalized} from the left gives a difference of at least
\[
 s\left(1-\frac{s^2}{2h}\right)rw
 +\left(1-s-\frac{s(1+s^2/2)}{2h}\right)\Delta.
\]
Both coefficients are positive, since \eqref{eq:small} gives
\(s^2/(2h)<1\) and \(s(1+s^2/2)/(2h)<1/2<1-s\).
This proves \eqref{eq:normalized}. Equality requires
\(\Delta=0\) and \(rw=0\), hence \(a=b\in\{0,1/2,1\}\).
At the endpoints, equality in \eqref{eq:stability} follows from
\eqref{eq:profile} and \(Q_0,Q_1\in\E\). At the midpoint it follows
from \eqref{eq:ratio}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Lemma~\ref{lem:polar} shows that every member of \(\E\) is inscribed.
By Lemmas~\ref{lem:reduce} and~\ref{lem:comparison} and dihedral
invariance, every inscribed \(Q\) satisfies
\[
 \lambda(Q)-L\ge\gamma_n\rho_n(Q).
\]
Since \(\gamma_n>0\), equality \(\lambda(Q)=L\) implies
\(\rho_n(Q)=0\). The family \(\E\) is finite, so the vertex set of
\(Q\) then agrees with that of some \(E\in\E\). Taking convex hulls
gives \(Q=E\). Conversely \eqref{eq:profile} gives \(\lambda=L\)
on both orbits.

Lemma~\ref{lem:distance} gives \(\rho_n(Q_*)=M/2>0\), and
\eqref{eq:ratio} gives the value \(\gamma_n\) there. The equality
conditions in Lemmas~\ref{lem:reduce} and~\ref{lem:comparison}
leave only \(GQ_*\) outside \(\E\). Finally, as \(n\) tends to
infinity in either residue class, \(s/t\to1\), \(c\to1\), and
\(h\to1\) by \(0<U,V<s\). By \eqref{eq:trig}, both \(C\) and \(S\)
tend to \(1/\sqrt{2}\). Thus
\[
 \frac{\gamma_n}{t}
 =\frac{s}{t}\frac{\min\{cC,S\}}{2ch}
 \longrightarrow\frac{1}{2\sqrt{2}}.\qedhere
\]
\end{proof}

\section{Banach--Mazur distance and optimal positions}
\label{sec:bm}

For centrally symmetric convex bodies we translate the centers to
the origin and use the multiplicative distance
\[
 \BM(H,P)=\inf\{\ell\ge 1:TH\subseteq P\subseteq\ell TH
                   \text{ for some }T\in\mathrm{GL}(2,\R)\}.
\]
Allowing independent translations of the inner and outer copies
leaves this infimum unchanged. Indeed, if
\(a+TH\subseteq P\subseteq b+\ell TH\), reflection in the origin
gives the same inclusions with \(-a,-b\). Taking the Minkowski
average of the two inclusion chains cancels the translations,
since \((K+K)/2=K\) for every convex set \(K\).

\begin{proof}[Proof of Corollary~\ref{cor:BM}]
After centering, apply the inverse of the linear map taking \(P\)
to the centered copy of \(P'\). As \(T\) ranges over invertible
linear maps, \(TH\) ranges over all nondegenerate centered
parallelograms, since we may prescribe the images of two independent
half-diagonals. It therefore suffices to consider
\[
 Q=\conv\{\pm x,\pm y\}\subseteq P\subseteq\ell Q.
\]
Let \(X,Y\) be the boundary points of \(P\) on the rays through
\(x,y\), respectively. Write \(x=rX\), \(y=qY\), with \(0<r,q\le1\).
Then
\[
 Q\subseteq E:=\conv\{\pm X,\pm Y\}\subseteq P,
 \qquad P\subseteq\ell E.
\]
By Theorem~\ref{thm:main}, \(\ell\ge\lambda(E)\ge L_n\), and \(A\)
attains the bound. This proves the distance formula.

Suppose now that \(\ell=L_n\). Then \(E\in\E\). In each of the two
orbits there is a vertex \(p=\xi X+\eta Y\) of \(P\) such that
\(\xi\eta\ne 0\) and \(|\xi|+|\eta|=L_n\).
For \(E=A\), take \(X=(1,0)\), \(Y=(0,c)\) and use
\[
 (C,S)=C X+\frac{S}{c}Y.
\]
For \(E=B\), take \(X=(1,c)/L\), \(Y=(-1,c)/L\) and use
\[
 (1,0)=\frac{L}{2}X-\frac{L}{2}Y.
\]
Applying a symmetry of \(P\) transports each identity to the whole
orbit. Changing signs or interchanging \(X,Y\) preserves the required
conditions on the coefficients. Since \(p\in L_n Q\), we have
\[
 L_n=|\xi|+|\eta|\le\frac{|\xi|}{r}+\frac{|\eta|}{q}\le L_n.
\]
Both coefficients are nonzero, so \(r=q=1\) and \(Q=E\).
The converse follows from Theorem~\ref{thm:main}.
\end{proof}

\bibliographystyle{plain}
\bibliography{refs}

@article{Lassak2021,
  author  = {Lassak, Marek},
  title   = {{Banach--Mazur} distance from the parallelogram to the
             affine-regular hexagon and other affine-regular even-gons},
  journal = {Results in Mathematics},
  volume  = {76},
  number  = {2},
  year    = {2021},
  eid     = {62},
  doi     = {10.1007/s00025-021-01368-8},
  note    = {Article 62. \href{https://doi.org/10.1007/s00025-021-01368-8}{doi:10.1007/s00025-021-01368-8}}
}

@misc{LassakSzarek2026,
  author        = {Lassak, Marek and Szarek, Stanis{\l}aw J.},
  title         = {{Banach--Mazur} distance and related methods of comparing convex bodies},
  year          = {2026},
  archivePrefix = {arXiv},
  eprint        = {2611.21947},
  howpublished  = {\href{https://arxiv.org/abs/2611.21947}{arXiv:2611.21947}}
}

@article{GrundbacherKobos2026,
  author  = {Grundbacher, Florian and Kobos, Tomasz},
  title   = {On certain extremal {Banach--Mazur} distances and
             {Ader's} characterization of distance ellipsoids},
  journal = {Mathematika},
  volume  = {72},
  number  = {1},
  year    = {2026},
  eid     = {e70062},
  doi     = {10.1112/mtk.70062},
  note    = {Article e70062. \href{https://doi.org/10.1112/mtk.70062}{doi:10.1112/mtk.70062}}
}

\end{document}